\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,booktabs,microtype}
\usepackage[letterpaper,margin=1.12in]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\numberwithin{equation}{section}

\title[An additive-square-free word of diameter 9,946]
{Breaking the 10,000 Barrier: Infinite Additive-Square-Free Words on Four Integers of Diameter 9,946}
\author{Chunqing Liu}
\author{Chuyu Liu}
\date{}

\begin{document}
\begin{abstract}
There is an infinite word on \(\{1,137,9912,9947\}\) in which adjacent
nonempty blocks of equal length have unequal sums. Its alphabet has
diameter \(9{,}946\). The proof reduces possible equal sums to an exact
finite relation on triples of cuts in a substitutive source word.
The completeness of this relation gives a computer-assisted
certificate for all block lengths.
\end{abstract}
\maketitle

\section{The diameter bound}
A word on integers is \emph{additive-square-free} if it has no factor
\(XY\) with \(X,Y\) nonempty, \(|X|=|Y|\), and equal sums.
Since an Abelian square is an additive square under every integer
labeling, the three-letter obstruction to avoiding Abelian squares
\cite[Section~1]{keranen} shows that an infinite additive-square-free
word needs at least four letters. Liu and Liu \cite[Theorem~1.1]{ll}
constructed such a word on four integers and asked how small the
alphabet diameter \(\max T-\min T\) can be \cite[p.~10]{ll}.
Their construction gave the upper bound \(241{,}774{,}790\).

\begin{theorem}\label{thm:main}
There exists \(u:\N\to\Z\) of range \(\{1,137,9912,9947\}\) such that
\[
\sum_{k=0}^{h-1}u(i+k)\ne\sum_{k=0}^{h-1}u(i+h+k)
\qquad (i\ge0,\ h\ge1).
\]
Consequently the least diameter of a four-integer alphabet supporting
an infinite additive-square-free word is at most \(9{,}946\).
\end{theorem}

The construction uses an equal-length row for each letter of a
fixed source word. The row sums depend affinely on the source
letter. Thus a collision between two block sums forces a given
prefix-sum discrepancy at three jointly realizable source cuts.
A centered prefix bound makes the discrepancy finite even when the
cuts are arbitrarily far apart. The proof below determines exactly
the source states in this bounded region.

\section{The word and the collision equation}
Let \(A=\{0,1,2,5,8,11,14,15,16,17,20,23,26,29,30\}\).
For \(x\in A\) and \(0\le r\le68\), put
\[
H_x(r)=G_r+15\min(T_r,3x),
\]
using the arrays \(G,T\) from the source appendix of \cite{ll}.
Define \(\sigma(x)_r=H_x(r+1)-H_x(r)\) for \(0\le r<68\).
The arrays give \(H_x(0)=0\), \(H_x(68)=150+45x\),
\(0\le H_x(r)\le1500\), \(\sigma(x)_r\in A\), and
\(\sigma(30)_0=30\). The nested words \(\sigma^j(30)\) determine
a fixed point \(a\). Its prefix sum \(P(n)=\sum_{j<n}a_j\) satisfies
\begin{equation}\label{eq:source}
a_{68n+r}=\sigma(a_n)_r \quad (0\le r<68),\qquad
P(68n+r)=150n+45P(n)+H_{a_n}(r)\quad (0\le r\le68).
\end{equation}

For each \(x\in A\), let \(W_x\in\{0,1,2,3\}^{N}\) be the row
specified in the companion data, where \(N=45{,}112\).
Concatenate \(W_{a_0}W_{a_1}\cdots\) and read the four digits as
\(\lambda=(137,1,9912,9947)\) in that order. This defines \(u\).
The first eight digits are \((1,2,0,2,1,2,3,2)\), so all four labels occur.
Write \(U_x(r)\) for the weighted prefix of \(W_x\) through
\(r\) symbols and \(F(t)=\sum_{i<t}u(i)\).
The digit counts in \(W_x\) are
\[
 (11498,11498,11058,11058)+x(-12,-12,12,12).
\]
Hence \(U_x(N)=V+Sx\), where \(V=221{,}187{,}546\) and
\(S=236{,}652\), and
\begin{equation}\label{eq:rowprefix}
F(nN+p)=nV+SP(n)+U_{a_n}(p)\qquad (0\le p<N).
\end{equation}

For a triple write \(\Delta f=f_0-2f_1+f_2\).
Consider three physical cuts starting at \(nN+p\) with positive
gap \(qN+h\), \(0\le h<N\). Define
\[
 c_j=\left\lfloor\frac{p+jh}{N}\right\rfloor,\qquad
 r_j=p+jh-Nc_j\qquad(j=0,1,2).
\]
The row indices are \(n,n+H,n+2H+d\), where \(H=q+c_1\) and
\(d=c_2-2c_1\). Since \(\Delta r=-Nd\) and
\(\lvert\Delta r\rvert\le2(N-1)\), one has \(|d|\le1\).
Let \(x_j\) be the three source letters, and let \(w=\Delta P\)
at these row indices. Equation \eqref{eq:rowprefix} gives
\begin{equation}\label{eq:collision}
 \Delta F=Sw+D,\qquad D=\Delta\bigl(U_{x_j}(r_j)+c_jV\bigr).
\end{equation}
To bound \(w\) at a collision, set
\(E_x(r)=NU_x(r)-rV\). Then \(ND=\Delta E\).
The extreme values of \(E_x(r)\) for \(x\in A\) and \(0\le r<N\)
are
\[
 e_-=-19{,}511{,}340{,}310,\qquad
 e_+=320{,}762{,}339{,}234.
\]
If \(\Delta F=0\), then \(S\mid D\), \(w=-D/S\), and
\begin{equation}\label{eq:bound}
 |w|\le \left\lfloor\frac{2(e_+-e_-)}{NS}\right\rfloor=63 .
\end{equation}

\section{The exact source relation}
For \(B\ge72\), let \(R_B\) consist of the states
\((d,b,x_0,x_1,x_2,w)\) of nondecreasing triples
\(n,n+H,n+2H+d\), with \(H\ge0\), \(H+d\ge0\),
\(|d|\le1\), \(b=[H>0]\), \(x_j\) the three letters, and
\(|w|\le B\) for \(w=\Delta P\).

\begin{lemma}\label{lem:source}
The set \(R_B\) is the least closure of \((0,0,30,30,30,0)\)
under the following transitions. Append digits \(i,j,k\)
in base \(68\); for the new difference \(e\in\{-1,0,1\}\) require
\(k=e-68d+2j-i\) and \(0\le k<68\). If \(b=0\), also require
\(j-i\ge0\) and \(j-i+e\ge0\).
Replace the letters by their substitution digits, the flag by
\(b\lor(j>i)\), and replace \(w\) by
\[
 w'=45w+150d+H_{x_0}(i)-2H_{x_1}(j)+H_{x_2}(k).
\]
Retain the transition if \(|w'|\le B\).
\end{lemma}
\begin{proof}
For a realized parent, appending digits changes its first gap
to \(68H+j-i\), and the second gap of the child is larger
by \(e\). If \(H>0\) these are nonnegative without further
conditions. Formula \eqref{eq:source} gives the letter updates
and the formula for \(w'\), proving soundness.

Conversely, divide the three child indices by \(68\) and take
integer parts. They remain nondecreasing, and their second
difference has absolute value at most
\((1+2\cdot67)/68<2\). By \eqref{eq:source} the parent's
discrepancy satisfies
\[
 |w|\le (B+150+3000)/45\le B .
\]
Thus no parent is discarded. Iterating reaches the zero
triple, proving that the child lies in the least closure.
\end{proof}

\section{Exhaustion and proof of Theorem~\ref{thm:main}}
The finite test is to rule out, for each \(0\le p,h<N\) and each
\(x_0,x_1,x_2\in A\) with \(S\mid D\), the state
\[
 (d,b,x_0,x_1,x_2,-D/S)\in R_{72}.
\]
Use \(b=1\) if \(h=0\) or \(c_1=1\), and both flags otherwise.
Indeed the physical gap condition \(qN+h>0\) requires \(q>0\)
when \(h=0\), and \(c_1=1\) itself forces \(H>0\). These are
the only restrictions on the flag for a fixed \(p,h\).

The companion verifier computes the exact closure of
Lemma~\ref{lem:source}, giving \(91{,}230\) states. To evaluate
the test, it first compares endpoint and doubled middle
carried-prefix residues modulo \(S/12\), which divides \(S\).
It uses this prefilter only when each cut admits at most two
distinct residues. It then groups the letters at each cut by
their residue modulo \(S\). For every matching combination
it retains all letters of the corresponding groups and computes
\(-D/S\) with the full integer prefixes. Finally it queries the
state with the exact carry and each permitted flag. These filters
do not discard any triple with \(S\mid D\).

The verifier checks all \(2{,}035{,}092{,}544\) ordered pairs
\((p,h)\). Exactly \(45{,}770\) admit a matching combination
modulo \(S\). The resulting \(73{,}664{,}514\) state queries
all lie inside the certified bound and none is realized.
For an additive square, equations \eqref{eq:collision}
and \eqref{eq:bound} would put its actual source triple among
these queries, a contradiction. This proves the theorem.

\paragraph{Reproducibility.}
The companion data specify the fifteen rows and include the
integer verifier. In \texttt{Literal-D9946}, running
\texttt{python3 -IB verify.py} checks the rows and the
centered bounds, regenerates \(R_{72}\), and performs the
exhaustion. The deterministic construction is also specified
by two length-\(N\) templates, 74 disjoint replacement intervals,
and the fifteen rows of selector bits. The archive includes
the reconstruction, a second geometric verification, and a
replay with source bound \(128\), yielding the same conclusion.

\paragraph{Acknowledgment.}
AI tools assisted the discovery and preparation of the proof and
verification. The authors report partial human checking and understanding.

\end{document}